\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{microtype}
\allowdisplaybreaks[2]

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\sphere}{\Sph^{d-1}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\OO}{\mathrm O}
\newcommand{\cI}{\mathcal I}
\newcommand{\cP}{\mathcal P}
\newcommand{\cT}{\mathcal T}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title[Convex-body volume counterexamples]{Convex-body volume counterexamples\\
to hyperplane equipartition}
\author{Sihan Chen}
\address{Chongqing Bashu Science City Secondary School, Chongqing, China}
\email{3565586261@qq.com}
\date{November 18, 2026}

\begin{document}
\begin{abstract}
For every \(d\ge4\) and every ellipsoid in \(\R^d\), we construct
real-analytic convex bodies of positive curvature, converging smoothly
to that ellipsoid and having the same volume, whose volume admits no
equipartition by \(d\) affine hyperplanes. For \(d\ge6\), the bodies can
be chosen centrally symmetric. The four-dimensional construction
uses Sober\'on's cubic--quartic tensor nonvanishing theorem. We prove
a boundary-perturbation criterion that realizes this obstruction for
the uniform volume of a convex body; higher-dimensional examples
follow from a finite-dimensional transversality argument. We also
construct counterexamples to orthogonal equipartition near every
ellipsoid with distinct semiaxes in dimensions \(d\ge3\), with
central symmetry when \(d\ge4\). The counterexample property is
open in the Hausdorff topology, giving polytopal examples as well.
\end{abstract}
\maketitle

\section{Introduction}

An equipartition of a convex body \(K\subset\R^d\) by \(d\) affine
hyperplanes requires each of the \(2^d\) sign regions to have
Lebesgue volume \(2^{-d}\vol_d(K)\). The hyperplanes have arbitrary
offsets and directions. A convex body is a compact convex set
with nonempty interior.

Gr\"unbaum's question originates in \cite[Section~4(v)]{Grunbaum},
where it is phrased for continuous mass distributions. Its
convex-body volume formulation is stated explicitly in
\cite[Section~1]{BFHZ}. The general mass problem has a positive
answer in dimensions at most three by the elementary planar
argument and Hadwiger's theorem \cite{Hadwiger}. Avis
\cite{Avis} constructed high-dimensional point-set counterexamples,
and Sober\'on \cite{Soberon} recently constructed a smooth positive
density counterexample in dimension four. The surveys
\cite{BFHZ,RPS} discuss the mass-partition framework; the
measurable-set volume formulation in dimension four is recorded
in \cite[Problem~21.2.6]{Zivaljevic}.

Here the measure is required to be the uniform volume of one convex
body. A negative result for unrestricted densities does not by
itself supply such a body. We realize the four-dimensional tensor
obstruction of \cite{Soberon} by perturbing the boundary of a ball,
while retaining convexity and positive curvature.

If \(c\in\operatorname{int}K\), write
\[
 \rho_{K,c}(v)=\max\{r\ge0:c+rv\in K\},\qquad v\in\sphere .
\]
Smooth convergence below means convergence of these radial functions
in every fixed \(C^k(\sphere)\) norm.

\begin{theorem}\label{thm:main}
Let \(d\ge4\), and let \(E\subset\R^d\) be an ellipsoid with center
\(c\). There are \(\varepsilon_0>0\) and convex bodies
\(K_\varepsilon\), \(\abs{\varepsilon}<\varepsilon_0\), such that
\(K_0=E\) and:
\begin{enumerate}
\item \(\partial K_\varepsilon\) is real analytic and all its
principal curvatures are positive;
\item \(\vol_d(K_\varepsilon)=\vol_d(E)\), and
\(\rho_{K_\varepsilon,c}\to\rho_{E,c}\) in \(C^\infty(\sphere)\);
\item for every \(0<\abs{\varepsilon}<\varepsilon_0\),
\(K_\varepsilon\) has no equipartition by \(d\) affine hyperplanes.
\end{enumerate}
If \(d\ge6\), the bodies may be chosen centrally symmetric about \(c\).
\end{theorem}

Together with the low-dimensional positive results, this gives the
dimension threshold for uniform convex-body volume.

\begin{corollary}\label{cor:threshold}
Every convex body in \(\R^d\) admits an equipartition by \(d\) affine
hyperplanes if and only if \(d\le3\).
\end{corollary}

We also consider the restriction that the hyperplane normals be
mutually orthogonal. Maldonado and Rold\'an-Pensado \cite{MRP}
constructed measure counterexamples in dimensions at least three.
The following result realizes uniform-volume counterexamples near
a prescribed nonspherical reference shape.

\begin{theorem}\label{thm:orthogonal}
Let \(d\ge3\), and let \(E\subset\R^d\) be an ellipsoid with pairwise
distinct semiaxis lengths and center \(c\). There are real-analytic,
positively curved convex bodies \(K_\varepsilon\), smoothly converging
to \(E\), of the same volume as \(E\), which admit no equipartition by
\(d\) mutually perpendicular affine hyperplanes whenever
\(0<\abs{\varepsilon}\) is sufficiently small. For \(d\ge4\), they
may be chosen centrally symmetric about \(c\).
\end{theorem}

\begin{corollary}\label{cor:polytopes}
In every dimension \(d\ge4\) there are convex polytopes whose volume
has no equipartition by \(d\) affine hyperplanes. They can be chosen
centrally symmetric for \(d\ge6\). For orthogonal equipartitions,
polytopal counterexamples exist for \(d\ge3\), with central symmetry
for \(d\ge4\). In each assertion the polytopes can be chosen arbitrarily
close in Hausdorff distance to the reference ellipsoid in the
corresponding theorem, and with its volume.
\end{corollary}

\subsection*{Contribution and proof outline}

The use of sign correlations, reduction to frames near \(\OO(4)\),
and the cubic--quartic obstruction in dimension four come from
Sober\'on's work. We use his tensor theorem as an explicit external
input, restated in Theorem~\ref{thm:soberon}. The contribution here is
its boundary realization for uniform convex-body volume, together
with the proximity, symmetry, higher-dimensional and orthogonal
statements above.

The main technical point is Proposition~\ref{prop:transfer}.
Any sequence of equipartitions of small radial perturbations of a
ball must converge to an orthogonal frame through the origin.
For sign correlations involving at least three hyperplanes, changes
of angles and offsets contribute only \(o(\abs{\varepsilon})\).
The remaining first-order term is the spherical boundary
perturbation. A nonvanishing boundary obstruction therefore rules
out every affine equipartition, including configurations whose
hyperplanes move with \(\varepsilon\).

Section~\ref{sec:prelim} establishes the geometry and configuration
estimates. Section~\ref{sec:transfer} proves the transfer criterion
with the offset and boundary limits written separately.
Sections~\ref{sec:four} and \ref{sec:high} prove
Theorem~\ref{thm:main}. The orthogonal and polytopal assertions are
proved in Sections~\ref{sec:orth} and \ref{sec:stability}.

\section{Boundary perturbations and equipartition coefficients}
\label{sec:prelim}

Throughout, \(B^d\) is the unit ball, \(\kappa_d=\vol_d(B^d)\), and
\(d\sigma\) is unnormalized surface measure on \(\sphere\).
A frame \(q=(q_1,\ldots,q_d)\in\OO(d)\) is identified with the
orthogonal matrix having these columns. Constants may depend on
\(d\) and on a fixed perturbation function, but not on its parameter.

\subsection{A volume-exact radial perturbation}

Let \(\phi\in C(\sphere)\). For sufficiently small real
\(\varepsilon\), define the radial body
\begin{equation}\label{eq:radial}
 \rho_\varepsilon(v)=(1+d\varepsilon\phi(v))^{1/d},\qquad
 K_\varepsilon=\{rv:v\in\sphere,\ 0\le r\le\rho_\varepsilon(v)\}.
\end{equation}
We take \(\abs{d\varepsilon}\norm{\phi}_\infty<1/2\).
Polar integration gives the exact identities
\begin{align}
 \vol_d(K_\varepsilon)
   &=\kappa_d+\varepsilon\int_\sphere\phi\,d\sigma,
       \label{eq:volume}\\
 \vol_d(K_\varepsilon\mathbin{\triangle}B^d)
   &=\abs{\varepsilon}\int_\sphere\abs{\phi}\,d\sigma .
       \label{eq:symdiff}
\end{align}

\begin{lemma}\label{lem:geometry}
If \(\phi\) is \(C^\infty\), then for sufficiently small
\(\abs{\varepsilon}\), \(K_\varepsilon\) is a convex body with
positive principal curvatures and
\(\rho_\varepsilon\to1\) in \(C^\infty\).
If \(\phi\) is real analytic, its boundary is real analytic.
If \(\phi\) is even, \(K_\varepsilon=-K_\varepsilon\).
If \(\int\phi\,d\sigma=0\), its volume is exactly \(\kappa_d\).
\end{lemma}
\begin{proof}
Convergence in each fixed smooth norm follows from
\eqref{eq:radial}. To justify convexity directly, define the squared
gauge
\[
 g_\varepsilon(x)=
 \frac{\abs{x}^2}{\rho_\varepsilon(x/\abs{x})^2}\quad(x\ne0),
 \qquad g_\varepsilon(0)=0.
\]
Its Hessian on the unit sphere converges uniformly to \(2\Id\).
Positive homogeneity makes the Hessian uniformly positive definite
on \(\R^d\setminus\{0\}\). Also \(g_\varepsilon\) is \(C^1\) at zero,
with gradient zero. Its restriction to any line is therefore convex,
including a line through zero, so its sublevel set
\(K_\varepsilon=\{g_\varepsilon\le1\}\) is convex.
On \(g_\varepsilon=1\), Euler's identity gives
\(x\cdot\nabla g_\varepsilon=2\), and the second fundamental form is
the positive Hessian restricted to the tangent space, divided by
\(\abs{\nabla g_\varepsilon}\).
This proves positive curvature. Analyticity follows from the
analytic radial parametrization; symmetry follows from evenness.
The volume assertion is \eqref{eq:volume}.
\end{proof}

\subsection{Sign correlations and all affine configurations}

For unit normals \(u=(u_1,\ldots,u_d)\), offsets
\(t=(t_1,\ldots,t_d)\), and \(I\subset[d]=\{1,\ldots,d\}\), put
\begin{equation}\label{eq:walsh}
 W_I(K;u,t)=\int_K\prod_{i\in I}\sgn(u_i\cdot x-t_i)\,dx .
\end{equation}
The empty product is one. The value of \(\sgn(0)\) is irrelevant.

\begin{lemma}\label{lem:walsh}
The hyperplanes \(u_i\cdot x=t_i\) equipartition \(K\) if and only if
\(W_I(K;u,t)=0\) for every nonempty \(I\subset[d]\).
\end{lemma}
\begin{proof}
For \(s=(s_1,\ldots,s_d)\in\{-1,1\}^d\), the indicator of its sign
region equals, outside the hyperplanes,
\[
 2^{-d}\prod_{i=1}^d\bigl(1+s_i\sgn(u_i\cdot x-t_i)\bigr).
\]
Its integral is
\(2^{-d}\sum_{I\subset[d]}(\prod_{i\in I}s_i)W_I(K;u,t)\).
The characters \(\prod_{i\in I}s_i\) form a basis on the sign cube;
their orthogonality proves both implications.
\end{proof}

\begin{lemma}\label{lem:configuration}
Suppose \(\varepsilon_m\to0\) through nonzero values and
\((u^m,t^m)\) equipartitions the radial bodies \eqref{eq:radial}.
Then
\begin{equation}\label{eq:config-estimates}
 \max_i\abs{t_i^m}=O(\abs{\varepsilon_m}),\qquad
 \max_{i\ne j}\abs{u_i^m\cdot u_j^m}=O(\abs{\varepsilon_m}).
\end{equation}
After passage to a subsequence, \(u_i^m\to q_i\), where
\(q\in\OO(d)\).
\end{lemma}
\begin{proof}
Write \(D=B^d\). Since every hyperplane bisects \(K_{\varepsilon_m}\),
\eqref{eq:symdiff} and Lemma~\ref{lem:walsh} imply
\[
 \abs{W_{\{i\}}(D;u^m,t^m)}
 \le \vol_d(K_{\varepsilon_m}\mathbin{\triangle}D)
 \le C\abs{\varepsilon_m}.
\]
For a unit normal and \(\abs{s}<1\),
\[
 W_{\{i\}}(D;u,s)
 =-2\kappa_{d-1}\int_0^s(1-r^2)^{(d-1)/2}\,dr .
\]
This is strictly decreasing, vanishes only at zero, and has
derivative bounded away from zero near zero. Consequently each
\(t_i^m=O(\abs{\varepsilon_m})\). The same conclusion follows first
by forcing \(\abs{t_i^m}<1/2\) and then using the displayed derivative
bound, so the estimate is uniform in the normal.

Changing one offset to zero changes a sign product only in the
corresponding slab. A slab of width \(\abs{s}\) in \(D\) has volume
at most \(\kappa_{d-1}\abs{s}\). Hence
\[
 \abs{W_{\{i,j\}}(D;u^m,t^m)
       -W_{\{i,j\}}(D;u^m,0)}
 \le 2\kappa_{d-1}(\abs{t_i^m}+\abs{t_j^m}).
\]
The two-sign correlation in a rotationally invariant ball is
\begin{equation}\label{eq:angle}
 \kappa_d^{-1}W_{\{i,j\}}(D;u,0)
 =1-\frac2\pi\arccos(u_i\cdot u_j)
 =\frac2\pi\arcsin(u_i\cdot u_j).
\end{equation}
Indeed, in the plane spanned by the two normals, the angular
proportion on which the signs disagree is
\(\arccos(u_i\cdot u_j)/\pi\); rotational invariance gives the same
proportion of ball volume.
The coefficient over \(K_{\varepsilon_m}\) is zero, and its
difference from the coefficient over \(D\) is bounded by
\eqref{eq:symdiff}. Since \(\abs{\arcsin r}\ge\abs r\) for
\(\abs r\le1\), this proves the second estimate in
\eqref{eq:config-estimates}. Compactness of
\((\sphere)^d\) gives a convergent subsequence, whose limiting
normals are pairwise orthogonal.
\end{proof}

\section{The first-order boundary obstruction}\label{sec:transfer}

For \(\abs I\ge3\), define
\begin{equation}\label{eq:T}
 T_I(\phi,q)=\int_\sphere\phi(v)
            \prod_{i\in I}\sgn(q_i\cdot v)\,d\sigma(v),
 \qquad q\in\OO(d).
\end{equation}
The map \(q\mapsto T_I(\phi,q)\) is continuous by dominated
convergence: the exceptional great spheres have surface measure zero.

\subsection{Centered correlations have no linear angular term}

\begin{lemma}\label{lem:centered}
Let \(u_1,\ldots,u_d\) be unit vectors whose Gram matrix is
\(G=\Id+E\), with \(\norm E\) sufficiently small. For \(\abs I\ge3\),
\[
 \abs{W_I(B^d;u,0)}\le C_d\norm E^2.
\]
\end{lemma}
\begin{proof}
A uniformly distributed point of the ball and a standard Gaussian
have the same uniformly distributed direction. Signs of homogeneous
linear forms depend only on this direction. Thus, if \(Y_G\) is a
centered Gaussian vector with covariance \(G\),
\[
 \kappa_d^{-1}W_I(B^d;u,0)
  =\mathbb E\prod_{i\in I}\sgn((Y_G)_i).
\]
The covariance is positive definite near \(\Id\), and its density is
\[
 p_G(y)=(2\pi)^{-d/2}(\det G)^{-1/2}
                  \exp\bigl(-\tfrac12y^TG^{-1}y\bigr).
\]
At \(G=\Id\), its directional derivative in a symmetric direction
\(E\) is
\begin{equation}\label{eq:gaussian-derivative}
 Dp_{\Id}[E](y)=
 \tfrac12\bigl(y^TEy-\tr E\bigr)p_{\Id}(y).
\end{equation}
The integral of the sign product against \(p_{\Id}\) is zero.
Its integral against every term in \eqref{eq:gaussian-derivative}
is also zero: a monomial of degree at most two leaves at least
one of the three or more specified coordinates available for an
odd reflection.

For completeness, on a fixed neighborhood
\(\norm{G-\Id}<1/2\), second derivatives of \(p_G\) in the matrix
entries are bounded in absolute value by
\(C_d(1+\abs y^4)e^{-c_d\abs y^2}\).
This is integrable uniformly in \(G\). Taylor's formula in \(L^1\)
therefore bounds the remaining integral by \(C_d\norm E^2\).
\end{proof}

\subsection{Small offsets do not restore the higher correlations}

\begin{lemma}\label{lem:offsets}
Under the assumptions of Lemma~\ref{lem:configuration}, for every
\(\abs I\ge3\),
\begin{equation}\label{eq:small-ball-coefficient}
 W_I(B^d;u^m,t^m)=o(\abs{\varepsilon_m}).
\end{equation}
\end{lemma}
\begin{proof}
By Lemmas~\ref{lem:configuration} and \ref{lem:centered},
\[
 W_I(B^d;u^m,0)=O(\abs{\varepsilon_m}^2).
\]
Change the offsets with indices in \(I\), one at a time. At the
step changing index \(i\), the change of the coefficient is exactly
\begin{equation}\label{eq:offset-coarea}
 -2\int_0^{t_i^m} F_{i,m}(s)\,ds,\qquad
 F_{i,m}(s)=
 \int_{B^d\cap\{u_i^m\cdot x=s\}}
 \prod_{j\in I\setminus\{i\}}\sgn(u_j^m\cdot x-\widehat t_j^m)
 \,d\mathcal H^{d-1}(x).
\end{equation}
Here each \(\widehat t_j^m\) is either zero or \(t_j^m\).
The signed integral also covers \(t_i^m<0\).

We claim that \(F_{i,m}(s)=o(1)\) uniformly for \(s\) between zero
and \(t_i^m\). To see this, choose any sequence of such \(s=s_m\).
Choose orthogonal maps \(R_m\to\Id\) with \(R_mq_i=u_i^m\).
The parametrization
\[
 x=s_m u_i^m+\sqrt{1-s_m^2}\,R_my,\qquad
 y\in B^d\cap q_i^\perp,
\]
has surface Jacobian \((1-s_m^2)^{(d-1)/2}\).
For almost every \(y\), its sign product converges to
\(\prod_{j\in I\setminus\{i\}}\sgn(q_j\cdot y)\).
The excluded sets \(q_j\cdot y=0\) have zero
\((d-1)\)-dimensional measure in this disk.
The limiting integral is zero: reflection in any one of the
directions \(q_j\), \(j\in I\setminus\{i\}\), reverses the product
and preserves the disk. Dominated convergence proves convergence
to zero for every choice of \(s_m\), which also proves the claimed
uniformity. Since \(t_i^m=O(\abs{\varepsilon_m})\),
\eqref{eq:offset-coarea} is \(o(\abs{\varepsilon_m})\).
There are only finitely many changes of offsets, proving
\eqref{eq:small-ball-coefficient}.
\end{proof}

\subsection{The shell term and the transfer criterion}

\begin{lemma}\label{lem:shell}
Suppose \(u^m\to q\in\OO(d)\), \(t^m\to0\), and
\(\varepsilon_m\to0\) through nonzero values. For every
\(I\subset[d]\),
\[
 \frac{W_I(K_{\varepsilon_m};u^m,t^m)
       -W_I(B^d;u^m,t^m)}{\varepsilon_m}
 \longrightarrow T_I(\phi,q),
\]
where \eqref{eq:T} is used also for smaller index sets.
\end{lemma}
\begin{proof}
The difference is the signed shell integral
\[
 \int_\sphere\int_1^{\rho_{\varepsilon_m}(v)}
 r^{d-1}\prod_{i\in I}\sgn(r\,u_i^m\cdot v-t_i^m)\,dr\,d\sigma(v).
\]
For \(v\) outside the finitely many great spheres
\(q_i\cdot v=0\), all signs on the shrinking radial interval
eventually agree with the limiting signs. Its signed radial
volume is exactly
\[
 \int_1^{\rho_{\varepsilon_m}(v)}r^{d-1}\,dr
 =\varepsilon_m\phi(v).
\]
The inner integral divided by \(\varepsilon_m\) is bounded in
absolute value by \(\abs{\phi(v)}\), including negative parameters
and inward perturbations. Dominated convergence gives the result.
\end{proof}

\begin{proposition}[Boundary transfer]\label{prop:transfer}
Let \(\phi\in C(\sphere)\). If a sequence
\(\varepsilon_m\to0\), \(\varepsilon_m\ne0\), admits affine
equipartitions of \(K_{\varepsilon_m}\), then some
\(q\in\OO(d)\) satisfies
\begin{equation}\label{eq:necessary}
 T_I(\phi,q)=0\qquad\text{for every }\abs I\ge3.
\end{equation}
Consequently, if the functions in \eqref{eq:necessary} have no
common zero on \(\OO(d)\), then \(K_\varepsilon\) has no affine
equipartition whenever \(0<\abs{\varepsilon}\) is sufficiently small.
\end{proposition}
\begin{proof}
Take the limiting orthogonal frame supplied by
Lemma~\ref{lem:configuration}. The coefficient over
\(K_{\varepsilon_m}\) is zero. Divide it by \(\varepsilon_m\),
use Lemma~\ref{lem:offsets} for the ball contribution and
Lemma~\ref{lem:shell} for the difference. This proves
\eqref{eq:necessary}. If the last conclusion failed, one could
choose such a sequence with \(\varepsilon_m\to0\), contradicting
the absence of a common zero.
\end{proof}

\begin{remark}\label{rem:transfer}
The argument excludes moving affine configurations, not merely
centered orthogonal ones. Lemma~\ref{lem:centered} controls the
change of directions and Lemma~\ref{lem:offsets} controls the
change of offsets. These estimates are what permit the spherical
obstruction to be used for the full affine problem.
\end{remark}

\section{The four-dimensional construction}\label{sec:four}

The sole nonvanishing input needed in dimension four is the
following theorem. We state its attribution separately from the
boundary-transfer argument.

\begin{theorem}[Sober\'on {\cite[Theorem~2]{Soberon}}]
\label{thm:soberon}
There exist symmetric multilinear forms
\(A:(\R^4)^3\to\R\) and \(B:(\R^4)^4\to\R\) such that, for every
\(q=(q_1,q_2,q_3,q_4)\in\OO(4)\), the five numbers
\[
 A(q_1,q_2,q_3),\quad A(q_1,q_2,q_4),\quad
 A(q_1,q_3,q_4),\quad A(q_2,q_3,q_4),\quad
 B(q_1,q_2,q_3,q_4)
\]
do not all vanish.
\end{theorem}

The cited version is v2, whose Section~3 gives a non-computational
proof of this theorem. We do not reprove that external theorem here.

\begin{remark}[An explicit choice of the perturbation]\label{rem:explicit}
The tensors in \cite[Theorem~3]{Soberon} make the construction
concrete. In coordinates \(x=(x_1,x_2,x_3,x_4)\), set
\[
 M=\begin{pmatrix}
 0&1&1&1\\
 1&1&0&0\\
 1&0&2&0\\
 1&0&0&4
 \end{pmatrix},\qquad N=M+e_1e_1^T,
\]
and define the symmetric tensors by their diagonal polynomials
\[
 A_\tau(x,x,x)=x_1x^TMx+6\tau x_2x_3x_4,\qquad
 B(x,x,x,x)=(x^TNx)^2.
\]
Sober\'on's theorem states that \(A_\tau,B\) have the required
nonvanishing property for every sufficiently small fixed \(\tau>0\).
For such a fixed \(\tau\), one may therefore use
\begin{equation}\label{eq:explicit-phi}
 \phi(v)=v_1v^TMv+6\tau v_2v_3v_4+(v^TNv)^2-5,
 \qquad v\in\Sph^3.
\end{equation}
The cubic terms have zero mean. The standard fourth spherical
moments give
\[
 \frac{1}{\sigma(\Sph^3)}
 \int_{\Sph^3}(v^TNv)^2\,d\sigma(v)
 =\frac{(\tr N)^2+2\tr(N^2)}{4\cdot6}
 =\frac{64+56}{24}=5.
\]
Thus \eqref{eq:explicit-phi} has zero mean, and
\(\rho_\varepsilon(v)=(1+4\varepsilon\phi(v))^{1/4}\)
is an explicit defining formula for the family in dimension four.
The parameter \(\tau\) is fixed first; \(\varepsilon\) is then
chosen sufficiently small. Both smallness assertions are existence
statements, with no numerical lower bound on their allowed ranges.
\end{remark}

\begin{proposition}\label{prop:four}
There is a real-analytic family of positively curved convex bodies
in \(\R^4\), of volume \(\kappa_4\), converging smoothly to \(B^4\),
with no equipartition by four affine hyperplanes for all sufficiently
small nonzero parameters.
\end{proposition}
\begin{proof}
Take \(A,B\) from Theorem~\ref{thm:soberon}, and set
\[
 \phi_0(v)=A(v,v,v)+B(v,v,v,v),\qquad
 \phi(v)=\phi_0(v)-
      \frac{1}{\sigma(\Sph^3)}\int_{\Sph^3}\phi_0\,d\sigma .
\]
The subtracted constant has zero correlation with every nonempty
orthogonal sign product, so
\(T_I(\phi,q)=T_I(\phi_0,q)\).

To compute these correlations, write \(v=\sum_{i=1}^4z_iq_i\).
Multiplication by a triple sign product leaves, in a cubic
polynomial, only the monomial with exponent one in the three
specified coordinates. All other monomials integrate to zero by
coordinate reflection. The quartic contribution to a triple
correlation is zero by the antipodal map. Thus, for distinct
\(i,j,k\),
\begin{equation}\label{eq:triple}
 T_{\{i,j,k\}}(\phi,q)=c_3 A(q_i,q_j,q_k),\qquad
 c_3=6\int_{\Sph^3}\abs{z_1z_2z_3}\,d\sigma(z)>0.
\end{equation}
For the fourfold correlation, only the quartic monomial with all
four exponents one survives:
\begin{equation}\label{eq:quadruple}
 T_{[4]}(\phi,q)=c_4 B(q_1,q_2,q_3,q_4),\qquad
 c_4=24\int_{\Sph^3}\abs{z_1z_2z_3z_4}\,d\sigma(z)>0.
\end{equation}
The constants \(6\) and \(24\) are the numbers of permutations of
the corresponding distinct arguments in the symmetric multilinear
expansions.

Equations \eqref{eq:triple}--\eqref{eq:quadruple} and
Theorem~\ref{thm:soberon} show that the higher correlations have no
common zero. Proposition~\ref{prop:transfer} rules out all affine
equipartitions of \eqref{eq:radial} for small nonzero parameters.
Lemma~\ref{lem:geometry} gives analyticity, positive curvature,
smooth convergence and the exact volume.
\end{proof}

\section{Higher dimensions and prescribed ellipsoids}\label{sec:high}

\subsection{A finite-dimensional genericity argument}

Let \(\cP_d^0\) be the finite-dimensional space of restrictions to
\(\sphere\) of real polynomials of degree at most \(d\), with zero
spherical mean. No choice of polynomial representation is needed;
this is a space of functions on the sphere.

\begin{proposition}\label{prop:generic}
If \(d\ge5\), there is an open subset of full Lebesgue measure in
\(\cP_d^0\) whose elements have no common zero in
\eqref{eq:necessary}. If \(d\ge6\), the same assertion holds in
the even subspace of \(\cP_d^0\), using only even index sets
\(\abs I\ge4\).
Lebesgue measure here means Lebesgue measure after any linear
identification of the relevant function space with a Euclidean space.
\end{proposition}
\begin{proof}
Put \(\cI=\{I\subset[d]:\abs I\ge3\}\) and consider
\[
 \cT:\cP_d^0\times\OO(d)\longrightarrow\R^\cI,\qquad
 \cT(\phi,q)=(T_I(\phi,q))_{I\in\cI}.
\]
Changing variables \(v=qz\) gives
\[
 T_I(\phi,q)=\int_\sphere\phi(qz)
                    \prod_{i\in I}\sgn z_i\,d\sigma(z).
\]
Since \(\phi\) is a polynomial restriction, this is smooth jointly
in its coefficients and in \(q\), despite the sign functions.

For a fixed \(q\) and \(J\in\cI\), use the test polynomial
\[
 p_{J,q}(v)=\prod_{j\in J}(q_j\cdot v).
\]
Its mean is zero and its degree is at most \(d\).
Coordinate reflection gives
\begin{equation}\label{eq:diagonal-tests}
 T_I(p_{J,q},q)=
 \begin{cases}
 0,&I\ne J,\\[2pt]
 \displaystyle\int_\sphere\prod_{j\in J}\abs{z_j}\,d\sigma(z)>0,
       &I=J.
 \end{cases}
\end{equation}
Therefore the derivative of \(\cT\) in the polynomial variable is
surjective at every \((\phi,q)\). Its zero set \(Z\) is a smooth
submanifold of codimension
\[
 r=\abs{\cI}=2^d-1-d-\binom d2.
\]
For \(d\ge5\),
\begin{equation}\label{eq:dim-count}
 r>\dim\OO(d)=\binom d2,
 \quad\text{equivalently}\quad 2^d>d^2+1.
\end{equation}
The inequality holds at \(d=5\), and its strictness persists on
increasing \(d\). The projection \(Z\to\cP_d^0\) has
lower-dimensional domain than target. Its image has Lebesgue
measure zero by Sard's theorem, applied on a countable atlas.
That image is also closed: from a convergent sequence of
polynomials in the image, extract a convergent sequence of frames
using compactness of \(\OO(d)\). Its complement is therefore open
and has full measure.

For even polynomials, let
\(\cI_{\mathrm{ev}}=\{I\subset[d]:\abs I\ge4,\ \abs I\text{ even}\}\).
The polynomials \(p_{J,q}\) are now even, and the same diagonal
test proves surjectivity. The target dimension is
\[
 r_{\mathrm{ev}}=2^{d-1}-1-\binom d2>\binom d2
 \qquad(d\ge6).
\]
At \(d=6\) this is \(16>15\); the equivalent inequality
\(2^{d-1}>d(d-1)+1\) persists for larger \(d\).
The identical projection argument proves the assertion.
\end{proof}

\subsection{Affine transfer and proof of the main theorem}

\begin{lemma}\label{lem:affine}
An invertible affine map preserves the existence of an
equipartition by \(d\) affine hyperplanes. It preserves real-analytic
boundaries and positive principal curvatures of convex bodies.
For a fixed such map, it also preserves smooth convergence of
radial functions about the corresponding interior points.
\end{lemma}
\begin{proof}
Let \(x=c+Ay\). The inverse image of a hyperplane is a hyperplane,
and all sign-region volumes are multiplied by the same number
\(\abs{\det A}\). For a smooth boundary parametrization, the second
fundamental form after the change of variables is the original
positive form divided by a positive normalizing factor. This
proves preservation of positive curvature; analyticity follows
from the analytic change of variables.
If \(K\) is radial about zero, then
\[
 \rho_{c+AK,c}(v)=
 \frac{\rho_{K,0}(A^{-1}v/\abs{A^{-1}v})}{\abs{A^{-1}v}}.
\]
The sphere map and its positive denominator are fixed and smooth,
so the formula proves the convergence assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For \(d=4\), Proposition~\ref{prop:four} provides the required
mean-zero polynomial perturbation of the unit ball.
For \(d\ge5\), choose a polynomial from
Proposition~\ref{prop:generic}. If \(d\ge6\), choose it in the even
subspace. Proposition~\ref{prop:transfer} excludes equipartitions
for all sufficiently small nonzero parameters, and
Lemma~\ref{lem:geometry} supplies the remaining properties.

Write the prescribed ellipsoid as \(E=c+AB^d\), with \(A\)
invertible, and apply \(x=c+Ay\) to the constructed family.
Lemma~\ref{lem:affine} gives the assertions about equipartitions,
curvature and smooth convergence. Equation~\eqref{eq:volume}
and the zero mean give the exact volume of \(E\).
An even perturbation gives symmetry about \(c\).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:threshold}]
The one-dimensional assertion follows by bisecting an interval.
In the plane, bisect the body by one line and apply the ham-sandwich
theorem to its two parts to find a second line bisecting both.
Hadwiger's theorem \cite{Hadwiger} gives the assertion in dimension
three. Theorem~\ref{thm:main} supplies counterexamples in each
dimension \(d\ge4\).
\end{proof}

\section{Orthogonal equipartitions near ellipsoids}\label{sec:orth}

An affine map need not preserve orthogonality. The distinct axes of
the reference ellipsoid allow us to control precisely which
orthogonal configurations can survive in the limit.

\begin{proof}[Proof of Theorem~\ref{thm:orthogonal}]
Translations and orthogonal transformations preserve the problem.
We may therefore assume that the center is zero and
\[
 E=AB^d,\qquad A=\operatorname{diag}(a_1,\ldots,a_d),
 \quad a_i>0,\quad a_i\ne a_j\ (i\ne j).
\]
For the first assertion take
\(\phi(v)=v_1v_2v_3\). This polynomial has zero mean.
Construct \(K_\varepsilon\) by \eqref{eq:radial}, and consider
\(AK_\varepsilon\).

Suppose that along a sequence of nonzero parameters tending to
zero, \(AK_{\varepsilon_m}\) admits an orthogonal equipartition.
Its unit normals form an orthogonal matrix
\(U^m=(u_1^m,\ldots,u_d^m)\).
Pulling back its hyperplanes under \(A\) gives an equipartition
of \(K_{\varepsilon_m}\), with unit normals
\[
 v_i^m=\frac{Au_i^m}{\abs{Au_i^m}}.
\]
The offsets are divided by the same positive normalization factors.
Take a subsequence \(U^m\to U\in\OO(d)\).
Proposition~\ref{prop:transfer} says that the limiting \(v_i\) are
orthonormal and that their higher sign correlations with \(\phi\)
all vanish.

For \(i\ne j\), their orthogonality implies
\[
 (u_i)^TA^2u_j=0.
\]
Thus \(U^TA^2U\) is diagonal. Since the eigenvalues \(a_i^2\) are
distinct, the columns of \(U\) are a signed permutation of the
coordinate vectors. Positive diagonal normalization leaves these
vectors unchanged, so \(v\) is that same signed coordinate frame.

Choose the three indices \(I\) whose limiting normals correspond to
the first three coordinate axes. Then
\[
 T_I(\phi,v)=\pm\int_\sphere\abs{z_1z_2z_3}\,d\sigma(z)\ne0,
\]
contradicting Proposition~\ref{prop:transfer}. This excludes all
orthogonal equipartitions for sufficiently small nonzero parameters.

For \(d\ge4\), take instead
\(\phi(v)=v_1v_2v_3v_4\). It is even and has zero mean.
The same argument uses the four indices corresponding to those
axes and the nonzero integral of
\(\abs{z_1z_2z_3z_4}\). The resulting body is centrally symmetric.
Lemma~\ref{lem:geometry}, scaling by \(A\), and the radial formula
in Lemma~\ref{lem:affine} prove all geometric and volume assertions.
Finally undo the initial translation and rotation.
\end{proof}

\section{Hausdorff stability and polytopal examples}
\label{sec:stability}

\begin{lemma}\label{lem:closed}
Within the space of convex bodies with the Hausdorff metric,
the bodies admitting an equipartition by \(d\) affine hyperplanes
form a closed set. The same is true when the hyperplanes are
required to be mutually perpendicular.
\end{lemma}
\begin{proof}
Suppose \(K_m\to K\) in Hausdorff distance and \(K\) has nonempty
interior. All bodies lie in one ball of radius \(R\). For an
equipartition \((u^m,t^m)\), each hyperplane bisects a body of
positive volume and therefore intersects that ball. Consequently
\(\abs{t_i^m}\le R\). The normals and offsets have a convergent
subsequence, say \((u^m,t^m)\to(u,t)\).

Indicators of Hausdorff-convergent convex bodies with an
interior limit converge almost everywhere; their boundaries have
Lebesgue measure zero. Outside the finitely many limiting
hyperplanes, the sign products converge as well.
Dominated convergence in a common bounding ball gives
\[
 W_I(K_m;u^m,t^m)\longrightarrow W_I(K;u,t)
 \qquad(I\subset[d]).
\]
Every nonempty coefficient on the left is zero. The limiting
configuration therefore equipartitions \(K\), by
Lemma~\ref{lem:walsh}. If the normals were orthonormal, their
limits remain orthonormal. No independence assumption on a
general limiting configuration is needed.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:polytopes}]
By Lemma~\ref{lem:closed}, the absence of an equipartition is open.
Approximate a counterexample in Theorem~\ref{thm:main} or
Theorem~\ref{thm:orthogonal} by convex polytopes in Hausdorff
distance. Such approximations are standard for convex bodies
\cite{Schneider}; in the centrally symmetric case, take convex
hulls of finite antipodally paired boundary nets.
All sufficiently close approximants retain the absence of the
corresponding equipartition.

Their volumes converge to the desired volume. Dilating each
approximant about the reference center by a factor tending to one
makes the volumes exactly equal. Positive dilations preserve both
ordinary and orthogonal equipartitionability, and preserve central
symmetry. First choosing the smooth counterexample close to the
reference ellipsoid and then choosing the polytopal approximation
proves the stated proximity.
\end{proof}

\begin{remark}
The smooth approximations in the main theorems are in every fixed
\(C^k\) norm. The polytopal approximation is in Hausdorff distance.
The central-symmetry assertion for unrestricted affine hyperplanes
is proved here only for \(d\ge6\); the even-polynomial dimension
count used above does not establish it in dimensions four or five.
\end{remark}

\section*{Use of artificial intelligence}
ChatGPT assisted with mathematical exploration, checking arguments,
organizing the exposition, and preparing the \LaTeX{} source.
The mathematical claims, the attribution of prior work, and the
final manuscript are the responsibility of the author.
The four-dimensional proof invokes Sober\'on's cited tensor
nonvanishing theorem; the present article introduces no numerical
certificate or computer-assisted existence step.

\end{document}